\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Schauder bases in a subspace and its quotient},pdfsubject={A proposed counterexample to the simultaneous basis problem}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\op}{\mathrm{op}}
\newcommand{\W}{\mathcal W}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\absconv}{absconv}
\DeclareMathOperator{\bc}{bc}
\title[Schauder bases in subspaces and quotients]
{Schauder bases in a subspace and its quotient}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{12 December 2026}

\begin{document}
\begin{abstract}
We propose a construction of a separable reflexive Banach space $X$
such that for every closed subspace $Y$ of $X$ at least one of $Y$
and $X/Y$ fails to have a Schauder basis. The space is an
$\ell_2$-sum of finite-dimensional spaces. The construction also gives
$n$-dimensional spaces $V_n$ for which the larger of the basis
constants of $U$ and $V_n/U$ tends to infinity uniformly over all
subspaces $U$ of $V_n$. The argument applies over both the real and
the complex field.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

We consider the problem of determining whether every separable
Banach space $X$ contains a closed subspace $Y$ such that both
$Y$ and $X/Y$ have a Schauder basis. This problem appears in
\cite[Chapter~4, Open Problem~5, p.~220]{fhhmz}.
Johnson and Rosenthal proved that one can choose $Y$ so that both
spaces have finite-dimensional Schauder decompositions, shrinking
when $X^*$ is separable \cite[Theorem~IV.4]{jr}. Lusky obtained
bases on both sides when $X$ contains an isomorphic copy of $c_0$
\cite{lusky}.

Szarek constructed a superreflexive space with an unconditional
finite-dimensional decomposition and no Schauder basis
\cite[Theorem~1.1]{szarek}. His construction uses finite-dimensional
spaces of rapidly increasing dimensions. At each stage, subspaces of a
prescribed dimension in the sum of the other blocks are sufficiently
close to Hilbert space \cite[Propositions~3.1 and~4.1]{szarek}.
In the present problem a subspace can involve all the summands.
We shall need estimates on quotients that are uniform in the kernel
of the quotient map.

Throughout, $\K$ is either $\R$ or $\C$, all operators are linear
over $\K$, and subspaces of Banach spaces are closed unless otherwise
specified. Quotients carry the quotient norm. We use $E\oplus_2 F$
for the direct sum with norm $(\|x\|_E^2+\|f\|_F^2)^{1/2}$.

\begin{theorem}\label{thm:main}
There are finite-dimensional spaces $E_k$ over $\K$ such that, for
\[
 X=\Big(\bigoplus_{k=1}^\infty E_k\Big)_{\ell_2},
\]
no subspace $Y$ of $X$ has the property that both $Y$ and $X/Y$
have Schauder bases. In particular, $X$ is separable and reflexive
and has an unconditional finite-dimensional decomposition.
\end{theorem}

For a Schauder basis $(z_i)$ with coordinate functionals $(z_i^*)$,
its basis constant is $\sup_j\|P_j\|$, where
\[
 P_0=0,\qquad P_jz=\sum_{i=1}^j z_i^*(z)z_i .
\]
This supremum is finite by the uniform boundedness principle.
For a finite basis we put $P_j=I$ after the last index. We denote
the infimum of the basis constants of all bases of $Z$ by $\bc(Z)$,
with $\bc(\{0\})=0$ and $\bc(Z)=\infty$ if $Z$ has no basis.
We record also the finite-dimensional consequence of the construction.

\begin{corollary}\label{cor:finite}
There are spaces $V_n$ over $\K$, with $\dim V_n=n$, such that
\[
 \lim_{n\to\infty}\ \inf_{U\subseteq V_n}
       \max\{\bc(U),\bc(V_n/U)\}=\infty .
\]
\end{corollary}

We describe the reduction to two quotient spaces. If $X$ is reflexive
and $Y\subseteq X$ has a basis, then the coordinate functionals of this
basis span a dense subspace of $Y^*$. Otherwise, by Hahn--Banach,
a nonzero member of $Y^{**}=Y$ would annihilate every coordinate
functional. The adjoints of the partial sum projections eventually
fix each member of this span and are uniformly bounded. They therefore
converge strongly to the identity on $Y^*$ and give the dual basis
with the same basis constant. Thus it suffices to consider
\begin{equation}\label{eq:two-quotients}
 X/Y\qquad\text{and}\qquad X^*/Y^\perp,
 \qquad Y^\perp=\{f\in X^*:f|_Y=0\}.
\end{equation}
Restriction to $Y$ identifies the second space isometrically with
$Y^*$.

For an operator $B:\K^n\to Z$ and a norm $\rho$ on $Z$ set
\begin{equation}\label{eq:d}
 d_\rho(B)=\left(\frac1n\sum_{i=1}^n\rho(Be_i)^2\right)^{1/2},
\end{equation}
where $e_1,\ldots,e_n$ is the standard basis of $\K^n$.
This is a norm on the space of operators. If $B$ has rank at most one,
then
\begin{equation}\label{eq:one}
 d_\rho(B)=n^{-1/2}\|B:\ell_2^n\to(Z,\rho)\|.
\end{equation}
Indeed, writing $Bx=\varphi(x)z$ gives
$\sum_i\rho(Be_i)^2=\|\varphi\|_{(\ell_2^n)^*}^2\rho(z)^2$.

Let $E$ be $\K^n$ with an arbitrary norm, let $F$ be a Banach space,
and write $X=E\oplus_2 F$. Identify $E^*$ with $\K^n$ by the linear
pairing $a(x)=\sum_i a_i x_i$. The maps of the first summands into
the two spaces in \eqref{eq:two-quotients} are
\[
 A_1x=(x,0)+Y,\qquad A_2a=(a,0)+Y^\perp .
\]
Replacing $E$ by $\ell_2^n$ in $X$ and taking the corresponding dual
norm on $X^*$ gives auxiliary quotient norms $\rho_1$ and $\rho_2$.
The underlying vector spaces and the two maps do not change.

\begin{lemma}\label{lem:alternative}
For every $Y\subseteq E\oplus_2 F$ one has
\[
 \max\{d_{\rho_1}(A_1),d_{\rho_2}(A_2)\}
 \ge \gamma,\qquad \gamma=\frac{1}{3\sqrt2}.
\]
\end{lemma}

\begin{proof}
Fix $i$. If $\rho_1(A_1e_i)<1/3$, choose $y\in Y$ such that
$\|(e_i,0)-y\|_{\ell_2^n\oplus_2 F}<1/3$. In this norm $\|y\|<4/3$,
whereas $|(e_i^*,0)(y)|>2/3$. In dual coordinates $e_i$ represents
$e_i^*$. Thus $\rho_2(A_2e_i)$, the norm of the restriction of
$(e_i^*,0)$ to $Y$ in the auxiliary norm, is greater than $1/2$.
For one of the two maps the corresponding lower bound $1/3$ holds
on at least $n/2$ coordinates. Now apply \eqref{eq:d}.
\end{proof}

For the quotient selected by Lemma~\ref{lem:alternative}, write
$A$ and $\rho$ for the corresponding map and auxiliary norm.
The aim is to make
\begin{equation}\label{eq:aim}
 \min\{d_\rho(TA),d_\rho((I-T)A)\}<\gamma/4
\end{equation}
for every projection $T$ of norm at most a prescribed $b$ in the
original quotient norm. If $T$ runs through the partial sum projections
of a basis of constant at most $b$, the numbers $d_\rho(TA)$ start at zero and converge to
$d_\rho(A)\ge\gamma$. By \eqref{eq:aim} they must avoid
$[\gamma/4,3\gamma/4]$. We shall use \eqref{eq:one} to show that two
successive terms cannot cross this interval.

Section~\ref{sec:finite} gives a uniform estimate for projections
when the second summand is a finite-dimensional Hilbert space.
In Section~\ref{sec:proof} we reduce the general case to that
estimate on a space depending on the projection. The auxiliary
norm in \eqref{eq:aim} will remain fixed throughout this reduction.

\section{Projections on finite-dimensional quotients}\label{sec:finite}

We write $|x|$ for the Euclidean norm and $\langle x,y\rangle=x^*y$
for the inner product, linear in the second variable. The symbol
$\|\cdot\|_{\op}$ refers to operator norms for Hilbert space norms.
For a map $B:\ell_2^n\to H$ into a Hilbert space set
\[
 [B]=\left(\frac1n\tr(B^*B)\right)^{1/2}
     =\left(\frac1n\sum_{i=1}^n |Be_i|^2\right)^{1/2}.
\]
Thus $[B]=d_{|\cdot|}(B)$. We use $c,C$ for positive absolute
constants whose values may change from line to line. Dependence on
other parameters is indicated by subscripts.

For a normed space $M$ put
\[
 \W_M(x,y)=\left(\frac{x+y}{\sqrt2},\frac{x-y}{\sqrt2}\right)
 \qquad ((x,y)\in M\oplus_2 M).
\]
We have $\W_M^2=I$ and $\|\W_M\|\le\sqrt2$. If $M$ is a Hilbert
space, $\W_M$ is an isometry. The estimate on $\W_M$ in the next
proposition will be used only in Section~\ref{sec:proof}.

\begin{proposition}\label{prop:finite}
For every sufficiently large $n$ and $0<\theta<1$ there is a norm
on $\K^n$ giving a space $E=E(n,\theta)$ with the following
properties. For $V=E$ and $V=E^*$ one has
\begin{equation}\label{eq:geometry}
 L^{-1}|x|\le\|x\|_V\le L|x|,\qquad
 \|\W_V\|\le 2^{\theta/2},\qquad L=n^{1/64}.
\end{equation}
Let $H$ be a finite-dimensional Hilbert space, let
$G\subseteq\K^n\oplus H$ be any subspace, and let
\[
 q:\K^n\oplus H\longrightarrow Z=(\K^n\oplus H)/G,
 \qquad Ax=q(x,0).
\]
Equip $Z$ with the norm $\|\cdot\|_Z$ induced by $V\oplus_2 H$ and
with the Hilbert norm $|\cdot|$ induced by $\ell_2^n\oplus_2 H$.
Suppose $[A]\ge a>0$ and $A(\K^n)\subseteq W\subseteq Z$.
If $T:W\to W$ satisfies $T^2=T$ and
$\|Tz\|_Z\le b\|z\|_Z$ for $z\in W$, where $b\ge1$, then
\begin{equation}\label{eq:estimate}
 \min\{[TA],[(I-T)A]\}\le C_{a,b}\,n^{-\theta/64}.
\end{equation}
The constant is independent of $n,\theta,H,G,W$ and $T$.
\end{proposition}

The maps $A$ and $TA$ take values in a space of unspecified dimension.
The two matrices used to test them will both have order $n$.
This permits us to choose the vectors in the following lemma before
choosing the quotient or the projection.

\begin{lemma}\label{lem:sample}
Put $m=n^3$, $\tau=n^{-1/4}$ and $L=n^{1/64}$. For all sufficiently
large $n$ there are real unit vectors $g_1,\ldots,g_m$ and
$h_1,\ldots,h_m$ in $\R^n$ such that
\begin{equation}\label{eq:cross}
 \max_{i,j}|\langle g_i,h_j\rangle|\le L^{-2}
\end{equation}
and the following assertion holds for each of the two families
$(v_i)=(g_i),(h_i)$. For every pair of $n\times n$ matrices $R,S$
over $\K$ there is an index $i$ for which
\begin{align}
 \left|v_i^* M v_i-\frac1n\tr M\right|
   &\le \tau\|M\|_{\op}\qquad(M=R,S),\label{eq:diagonal}\\
 \max_{j\ne i}|v_j^*Rv_i|&\le\tau\|R\|_{\op}.\label{eq:off}
\end{align}
\end{lemma}

\begin{proof}
Choose the $2m$ vectors independently with the uniform distribution
on the real unit sphere. We first recall the estimates, valid for
a vector $u$ with this distribution, $\|M\|_{\op}\le1$, $|z|\le1$
and $0<t<1$,
\begin{equation}\label{eq:sphere}
 \Prob\left\{\left|u^*Mu-\frac1n\tr M\right|>t\right\}
    +\Prob\{|z^*u|>t\}\le C\exp(-cnt^2).
\end{equation}
To see this, write $u=\xi/|\xi|$, where $\xi$ is a real standard
Gaussian vector. For real $\lambda_j$ with $|\lambda_j|\le1$ and
$|s|\le1/4$ one has
\[
 \log\E\exp\left(s\sum_{j=1}^n\lambda_j(\xi_j^2-1)\right)
 =\sum_{j=1}^n\left(-s\lambda_j-\tfrac12\log(1-2s\lambda_j)\right)
 \le Cns^2 .
\]
The exponential Markov inequality with $s$ a sufficiently small
constant times $t$, and then with $-s$, gives a bound
$2\exp(-cnt^2)$ for deviations exceeding $nt/8$. Apply this to
the eigenvalues of the symmetric parts of the real and imaginary
parts of $M$, and also to $\lambda_j=1$ for every $j$.
These symmetric parts have norm at most one on $\R^n$.
Outside the exceptional sets, $|\xi|^2\ge7n/8$ and
\[
 \left|u^*Mu-\frac1n\tr M\right|
 \le\frac{|\xi^*M\xi-\tr M|+\big||\xi|^2-n\big|}{|\xi|^2}
 \le t .
\]
The linear estimate follows by applying the one-dimensional Gaussian
tail estimate to the real and imaginary parts of $z^*\xi$ on
$\{|\xi|\ge\sqrt{n/2}\}$ and estimating the complementary event.
This proves \eqref{eq:sphere}. In particular, conditioning on $g_i$
and summing over the pairs $(i,j)$, the probability of failure of
\eqref{eq:cross} is at most $Cm^2\exp(-cnL^{-4})=o(1)$.

Fix one family and matrices $R,S$ of operator norm at most one.
For now replace all three right hand sides in
\eqref{eq:diagonal} and \eqref{eq:off} by the absolute tolerance
$\tau/2$. For either fixed matrix the probability that at least
$m/4$ indices fail the corresponding diagonal estimate is at most
\[
 2^m\big(C\exp(-c\sqrt n)\big)^{\lceil m/4\rceil}
\]
by independence and \eqref{eq:sphere}.

Suppose that at least $m/4$ indices $i$ have a witness $j(i)\ne i$
with $|v_{j(i)}^*Rv_i|>\tau/2$. Choose one witness for each such
$i$. Assigning every index to $I$ or $J$ independently with equal
probabilities gives $i\in I$, $j(i)\in J$ with probability $1/4$.
Consequently some partition has at least $m/16$ distinct indices
in $I$ with a witness in $J$.

Fix a partition with $I,J$ nonempty and condition on $(v_j)_{j\in J}$.
The events
\[
 \left\{\max_{j\in J}|v_j^*Rv_i|>\tau/2\right\},\qquad i\in I,
\]
are conditionally independent. Each has conditional probability at
most $Cm\exp(-c\sqrt n)$ by \eqref{eq:sphere} applied to $R^*v_j$.
Taking the union over subsets of $I$ and over partitions, we obtain
the upper bound
\[
 4^m\big(Cm\exp(-c\sqrt n)\big)^{\lceil m/16\rceil}
\]
for the probability of at least $m/4$ failures of the third estimate.

The space of pairs of matrices with norm
$\max\{\|R\|_{\op},\|S\|_{\op}\}$ has real dimension at most $4n^2$.
By volume comparison its unit ball has a $\tau/8$-net in that ball
of cardinality at most $(1+16/\tau)^{4n^2}$. The preceding failure
bounds are at most $\exp(-c'n^{7/2})$ for large $n$. Summing over
the net and the two families still gives $o(1)$. We may therefore
fix families satisfying \eqref{eq:cross} for which, at every net
point, fewer than $m/4$ indices fail each of the three tests.
In particular, there is a common good index.

Approximating a pair by a net point changes each centered diagonal
expression by at most $\tau/4$, since $|\tr M|/n\le\|M\|_{\op}$.
It changes each off-diagonal expression by at most $\tau/8$.
For general matrices apply this conclusion after dividing each
nonzero matrix by its own operator norm, leaving zero matrices
unchanged. Rescaling gives \eqref{eq:diagonal} and \eqref{eq:off}.
\end{proof}

We next construct the norm. The two families will play interchanged
roles under duality. We use a quadratic interpolation formula so that
the construction commutes with finite $\ell_2$-sums.

\begin{lemma}\label{lem:norm}
With the families of Lemma~\ref{lem:sample} and $0<\theta<1$ there is
a space $E=E(n,\theta)$ satisfying \eqref{eq:geometry} such that for
both choices
\[
 (V,v,w)=(E,g,h),\qquad (V,v,w)=(E^*,h,g)
\]
we have, with $s=L^\theta$,
\begin{align}
 \|v_i\|_V&\le s^{-1}\qquad(1\le i\le m),\label{eq:short}\\
 \|x\|_V&\le\max\{|x|,L\max_j|w_j^*x|\},\label{eq:v}\\
 \|z\|_{V^*}&\le\max\{|z|,L\max_j|v_j^*z|\}.\label{eq:vstar}
\end{align}
In the complex case the coordinate norms of $E$ and $E^*$ are
invariant under conjugation.
\end{lemma}

\begin{proof}
Write $B_2$ for the Euclidean unit ball of $\K^n$. Define a norm $p$
by its closed unit ball
\[
 B_p=\absconv\big(B_2\cup\{Lg_i:1\le i\le m\}\big)
       \cap\{x:L\max_j|h_j^*x|\le1\},
\]
where the absolutely convex hull is taken over $\K$.
We have $L^{-1}B_2\subseteq B_p\subseteq LB_2$. By \eqref{eq:cross},
$Lg_i\in B_p$ for every $i$. The second set in the intersection
gives $p^*(h_i)\le L^{-1}$, where $p^*$ denotes the dual norm.
Moreover,
\begin{equation}\label{eq:p}
 \begin{split}
 p(x)&\le\max\{|x|,L\max_j|h_j^*x|\},\\
 p^*(z)&\le\max\{|z|,L\max_j|g_j^*z|\}.
 \end{split}
\end{equation}
Indeed, dividing $x\ne0$ by the first maximum gives a point in $B_2$
satisfying all the inequalities defining the second set. For the
dual estimate take the supremum of $|z(x)|$ over the absolutely
convex hull. Here $z(x)=\sum_j z_jx_j$, and the $g_i,h_i$ are real.

For two norms $p_0,p_1$ on a finite-dimensional space define
\[
 \begin{split}
 K(t,x)^2&=\inf_{x=u+v}\big(p_0(u)^2+t^2p_1(v)^2\big),\qquad t>0,\\
 p_\theta(x)^2&=c_\theta\int_0^\infty
            t^{-2\theta}K(t,x)^2\,\frac{dt}{t},\qquad
 c_\theta^{-1}=\int_0^\infty\frac{t^{2-2\theta}}{1+t^2}\,\frac{dt}{t}.
 \end{split}
\]
For fixed $t$, $K(t,\cdot)$ is a quotient norm under the addition
map. The bound $K(t,x)\le\min\{p_0(x),tp_1(x)\}$ gives convergence,
and the triangle inequality in $L^2$ gives the triangle inequality
for $p_\theta$. For the scalar pair $(|\cdot|,|\cdot|)$ one has
$K(t,1)^2=t^2/(1+t^2)$, so the scalar norm is unchanged.

If $B$ maps one such pair into another with bounds $M_0,M_1>0$
at the respective endpoints, taking infima over decompositions gives
\[
 K_{\rm target}(t,Bx)\le M_0 K_{\rm source}(tM_1/M_0,x).
\]
A change of variable gives the bound $M_0^{1-\theta}M_1^\theta$
between the interpolated norms. Now take $p_0=|\cdot|$, $p_1=p$ and
let $E=(\K^n,p_\theta)$. Applying the last estimate to the maps
$\alpha\mapsto\alpha x$ and $x\mapsto z(x)$ gives
\[
 \|x\|_E\le |x|^{1-\theta}p(x)^\theta,\qquad
 \|z\|_{E^*}\le |z|^{1-\theta}p^*(z)^\theta .
\]
These inequalities and \eqref{eq:p} give
\eqref{eq:short}--\eqref{eq:vstar} for both choices of $V$.
The upper bounds $\|x\|_V\le L|x|$ also give the lower bounds by
duality. Conjugation preserves $B_p$, hence also the interpolated
unit ball and its polar.

Finally, on a pair of $\ell_2$-sums the infimum defining $K(t,\cdot)^2$
splits into the sum of the two coordinate infima. Integration shows
that the interpolated norm is the $\ell_2$-sum of the interpolated
norms. The endpoint bounds for the map $\W$ on two copies of our
space are $1$ and $\sqrt2$. Thus $\|\W_E\|\le 2^{\theta/2}$.
Taking adjoints gives the same estimate on $E^*\oplus_2 E^*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
Take the space given by Lemma~\ref{lem:norm}. Fix $V,H,G,W,T$ as
in the proposition and choose $(v,w)$ corresponding to $V$.
The Hilbert space adjoint $q^*$ maps $Z$ isometrically onto
$G^\perp$ in $\ell_2^n\oplus_2 H$ and $qq^*=I_Z$. In particular,
$\|A\|_{\op}\le1$. For $z\in Z$ put
\[
 \|z\|_{Z^*}=\sup_{\|y\|_Z\le1}|\langle z,y\rangle|,
\]
using the Hilbert inner product on the quotient to represent the
functional. We claim that
\begin{align}
 \|z\|_Z&\le |z|+L\max_j|\langle Aw_j,z\rangle|,\label{eq:q}\\
 \|z\|_{Z^*}&\le |z|+L\max_j|\langle Av_j,z\rangle|.\label{eq:qstar}
\end{align}
In fact, write $q^*z=(x,h)$, so that $x=A^*z$ and
$|z|^2=|x|^2+|h|^2$. Using $(x,h)$ as a representative and applying
\eqref{eq:v}, we obtain
\[
 \|z\|_Z\le(\|x\|_V^2+|h|^2)^{1/2}
 \le (|x|^2+|h|^2)^{1/2}+L\max_j|w_j^*x|.
\]
For the dual norm the pullback of $\langle z,\cdot\rangle$ by $q$
has the same norm and acts by
$(y,k)\mapsto x^*y+\langle h,k\rangle$. Thus in linear dual
coordinates
\[
 \|z\|_{Z^*}^2=\|\overline{x}\|_{V^*}^2+|h|^2
             =\|x\|_{V^*}^2+|h|^2.
\]
Only the block norm is used for the second equality. In particular,
$G$ need not be invariant under conjugation. Now \eqref{eq:vstar}
gives \eqref{eq:qstar}. We also have
\begin{equation}\label{eq:quotient-comparison}
 L^{-1}|z|\le\|z\|_Z\le L|z|,\qquad
 \|Av_i\|_Z\le s^{-1},
\end{equation}
by taking quotients in \eqref{eq:geometry} and using \eqref{eq:short}.

For $u$ uniform on the real unit sphere in $\R^n$, and for either
$\nu=\|\cdot\|_Z$ or $\nu=\|\cdot\|_{Z^*}$, we shall use the estimate
\begin{equation}\label{eq:mean}
 \big(\E\nu(Bu)^2\big)^{1/2}
 \le [B]+CL\sqrt{\frac{\log(2m)}n}\,\|B\|_{\op}
 \qquad(B:\K^n\to Z).
\end{equation}
Since $\E uu^*=I/n$, one has $\E|Bu|^2=[B]^2$ for either field.
For $\|B\|_{\op}=1$ the linear forms in \eqref{eq:q} and
\eqref{eq:qstar} at $Bu$ are $z_j^*u$ with $|z_j|\le1$.
By \eqref{eq:sphere},
\[
 \Prob\{\max_j|z_j^*u|>t\}\le\min\{1,Cm\exp(-cnt^2)\}
 \qquad(0<t<1).
\]
Integration against $2t\,dt$ gives
$\E\max_j|z_j^*u|^2\le C'\log(2m)/n$. This proves \eqref{eq:mean}
by the triangle inequality in $L^2$ and homogeneity.

Consider the orthogonal projection of $TA$ onto the span of $A$ for
the Hilbert--Schmidt inner product. Write
\begin{equation}\label{eq:residual}
 \lambda=\frac{\tr(A^*TA)}{\tr(A^*A)},\qquad
 B=TA-\lambda A,\qquad r=[B].
\end{equation}
Then $\tr(A^*B)=0$ and $B(\K^n)\subseteq W$.
By \eqref{eq:quotient-comparison}, $\|TA\|_{\op}\le bL^2$, and
Cauchy--Schwarz gives
\[
 |\lambda|\le [TA]/[A]\le bL^2/a,\qquad
 \|B\|_{\op}\le C_{a,b} L^2.
\]
In the rest of this proof $C$ may depend on $a,b$.

Apply Lemma~\ref{lem:sample} to $R=A^*B$ and $S=B^*B$.
For the index $i$ obtained there we have simultaneously
\begin{equation}\label{eq:test}
 \max_{1\le j\le m}|\langle Av_j,Bv_i\rangle|
       \le C\tau L^2,\qquad
 \left||Bv_i|^2-r^2\right|\le C\tau L^4 .
\end{equation}
For $j=i$ the first estimate uses $\tr R=0$. For $j\ne i$ it
uses \eqref{eq:off}. This is where the uniform choice of the two
families is needed, since $R$ and $S$ can depend on all their vectors.

Put $x=|Bv_i|$. Pairing \eqref{eq:residual} at $v_i$ with $Bv_i$,
and using \eqref{eq:qstar}, \eqref{eq:quotient-comparison} and
\eqref{eq:test}, we obtain
\[
 \begin{split}
 x^2
 &\le \|TAv_i\|_Z\,\|Bv_i\|_{Z^*}
        +|\lambda|\,|\langle Av_i,Bv_i\rangle|\\
 &\le \frac b s\big(x+C\tau L^3\big)+C\tau L^4 .
 \end{split}
\]
It follows that $x\le b/s+C\sqrt\tau L^2$. The second estimate in
\eqref{eq:test} now gives
\begin{equation}\label{eq:small}
 r\le C(s^{-1}+\sqrt\tau L^2)
   = C(n^{-\theta/64}+n^{-3/32})\le C' n^{-\theta/64}.
\end{equation}

It remains to use $T^2=T$. This gives $TB=(1-\lambda)TA$, while
$\E\langle Au,TAu\rangle=\tr(A^*TA)/n=\lambda[A]^2$.
Consequently
\[
 \begin{split}
 |\lambda(1-\lambda)|[A]^2
 &=|\E\langle Au,TBu\rangle|\\
 &\le b\big(\E\|Au\|_{Z^*}^2\big)^{1/2}
        \big(\E\|Bu\|_Z^2\big)^{1/2}.
 \end{split}
\]
The first mean on the right is bounded by \eqref{eq:mean}, as
$[A]\le\|A\|_{\op}\le1$. By \eqref{eq:mean} and \eqref{eq:small}
the second is at most
\[
 r+CL^3\sqrt{\frac{\log(2m)}n}
 \le C'\big(n^{-\theta/64}+n^{-29/64}\sqrt{\log(2n^3)}\big)
 \le C'' n^{-\theta/64}.
\]
Since $[A]\ge a$ and $\max\{|\lambda|,|1-\lambda|\}\ge1/2$,
we obtain
\[
 \min\{[TA],[(I-T)A]\}
 \le r+[A]\min\{|\lambda|,|1-\lambda|\}
 \le C_{a,b} n^{-\theta/64}.
\]
The proof uses $T$ only on $W$ and hence requires no extension of
$T$ to $Z$.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

Let $D\ge1$. We call a normed space $M$ $D$-Euclidean if it admits
a Hilbert norm $|\cdot|_M$ with
\[
 |x|_M\le\|x\|_M\le D|x|_M\qquad(x\in M).
\]
We first transfer Proposition~\ref{prop:finite} to a quotient of
$V\oplus_2 F$ with a possibly infinite-dimensional second summand.
The only parts of $F$ needed for a single projection are subspaces
of dimension at most $2n$ in a quotient of $F$.

\begin{proposition}\label{prop:transfer}
Fix $D,b\ge1$ and $0<\theta<1$. Let $V$ be either $E(n,\theta)$
or $E(n,\theta)^*$ from Proposition~\ref{prop:finite}.
Suppose every subspace of dimension at most $2n$ in every quotient
of $F$ is $D$-Euclidean. For a subspace $N$ of $V\oplus_2 F$, put
\[
 Z=(V\oplus_2 F)/N,\qquad Ax=(x,0)+N,
\]
and let $\rho$ be the quotient norm obtained by replacing $V$ by
$\ell_2^n$. If $d_\rho(A)\ge\gamma$, then every projection
$T:Z\to Z$ of norm at most $b$ in the original norm satisfies
\begin{equation}\label{eq:transferred}
 \min\{d_\rho(TA),d_\rho((I-T)A)\}
 \le D C_{\gamma/D,Db}\,n^{-\theta/64}.
\end{equation}
In particular, for $n\ge n_0(D,b,\theta)$ there is no Schauder
basis of $Z$ with basis constant at most $b$.
\end{proposition}

\begin{proof}
Let $U$ be the image of $N$ under the first coordinate projection and put
\[
 F_N=\{f\in F:(0,f)\in N\},\qquad F_0=F/F_N.
\]
If $(x,f)\in N$, define $Jx=f+F_N$. Two such choices of $f$ for
the same $x$ differ by an element of $F_N$. Thus $J:U\to F_0$ is
well defined and linear, and $\dim U\le n$. Taking the quotient first
by $\{0\}\oplus F_N$ gives the isometric identification
\[
 Z=(V\oplus_2 F_0)/G,\qquad G=\{(u,Ju):u\in U\}.
\]
In fact, for $x\in\K^n$ and $f_0\in F_0$,
\begin{equation}\label{eq:graph}
 \|(x,f_0)+G\|_Z^2
   =\inf_{u\in U}\big(\|x-u\|_V^2+\|f_0-Ju\|_{F_0}^2\big).
\end{equation}
For fixed $u$, the second term is obtained by taking the infimum
over the second coordinates $f$ for which $(u,f)\in N$. The same
formula with $|x-u|$ in place of $\|x-u\|_V$ gives $\rho$.

Fix $T$. Choose representatives $(x_i,f_i)\in V\oplus_2 F_0$
of $TAe_i$ for $1\le i\le n$ and set
\[
 H=J(U)+\operatorname{span}\{f_i:1\le i\le n\},\qquad
 W=A(\K^n)+TA(\K^n).
\]
Then $\dim H\le2n$. With the norm inherited from $F_0$ on $H$,
the quotient $(V\oplus_2 H)/G$ embeds isometrically into $Z$.
Indeed, $G$ is contained in $V\oplus_2 H$, so \eqref{eq:graph}
uses exactly the same representatives in the two quotients. The
same assertion holds for the auxiliary norms. This smaller quotient
contains $W$, and $T(W)\subseteq W$ since $T^2=T$.

Choose a Hilbert norm on $H$ with
$|h|_H\le\|h\|_{F_0}\le D|h|_H$. Denote by $\|\cdot\|'$ and
$|\cdot|$ the norms induced on the smaller quotient by
$V\oplus_2(H,|\cdot|_H)$ and $\ell_2^n\oplus_2(H,|\cdot|_H)$,
respectively. For $z\in W$ we have
\[
 \|z\|'\le\|z\|_Z\le D\|z\|',\qquad
 |z|\le\rho(z)\le D|z|.
\]
Thus $\|Tz\|'\le Db\|z\|'$ for $z\in W$ and
\[
 [B]\le d_\rho(B)\le D[B]\qquad (B:\K^n\to W).
\]
In particular $[A]\ge\gamma/D$. Proposition~\ref{prop:finite}
applied to $T|_W$ now yields \eqref{eq:transferred}. Both $H$ and
its Hilbert norm may depend on $T$. The norm $\rho$ and the constant
on the right hand side of \eqref{eq:transferred} do not.

Choose $n_0$ large enough that for all $n\ge n_0$ the construction
of Proposition~\ref{prop:finite} is available and
\begin{equation}\label{eq:threshold}
 D C_{\gamma/D,Db}\,n^{-\theta/64}<\gamma/4,\qquad
 2bL^2/\sqrt n<\gamma/2 .
\end{equation}
This is possible since $\theta>0$ is fixed and $L^2/\sqrt n=n^{-15/32}$.
Suppose $Z$ has a basis with partial sum projections $P_j$ of norm
at most $b$. Set $t_j=d_\rho(P_jA)$. We have $t_0=0$ and
$t_j\to d_\rho(A)\ge\gamma$, since $P_jAe_i\to Ae_i$ for each of
the finitely many $i$ and $\rho$ is equivalent to the original norm.
By \eqref{eq:transferred}, \eqref{eq:threshold} and the triangle
inequality, for each $j$ we have
\[
 t_j<\gamma/4\qquad\text{or}\qquad t_j>3\gamma/4 .
\]
On the other hand, $(P_j-P_{j-1})A$ has rank at most one.
Since $\rho(z)\le L\|z\|_Z$ and $\|Ax\|_Z\le L|x|$, formula
\eqref{eq:one} gives
\[
 |t_j-t_{j-1}|
 \le d_\rho((P_j-P_{j-1})A)
 \le 2bL^2/\sqrt n<\gamma/2 .
\]
This is impossible at the first index $j$ for which $t_j>3\gamma/4$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Take $V_n=E(n,1/2)$ for all sufficiently large $n$, and take
$V_n=\ell_2^n$ for the remaining indices. Fix $b\ge1$. With $F=\{0\}$
the hypothesis of Proposition~\ref{prop:transfer} holds with $D=1$.
For each $U\subseteq V_n$, Lemma~\ref{lem:alternative} selects one
of $V_n/U$ and $V_n^*/U^\perp$ for which $d_\rho(A)\ge\gamma$.
If $n\ge n_0(1,b,1/2)$, that quotient has no basis of constant at
most $b$. Since a basis of $U$ gives a dual basis of $U^*$ with the
same constant, we have
$\max\{\bc(U),\bc(V_n/U)\}\ge b$ for all such $n$ and all $U$.
The assertion follows by letting $b$ tend to infinity.
\end{proof}

For the infinite sum we need to arrange the hypothesis of
Proposition~\ref{prop:transfer} for the sum of all the blocks other
than the one under consideration. We use a finite-dimensional
consequence of the parallelogram identity.

\begin{lemma}\label{lem:euclidean}
For every positive integer $d$ there is an $\eta(d)>0$ with the
following property. If a Banach space $M$ satisfies
$\|\W_M\|\le1+\eta(d)$, every subspace of dimension at most $d$
in every quotient of $M$ is $2$-Euclidean.
\end{lemma}

\begin{proof}
The bound for $\W_M$ passes to subspaces by restriction. For
a subspace $N$ of $M$ the isometric identification
\[
 (M\oplus_2 M)/(N\oplus_2 N)=(M/N)\oplus_2(M/N)
\]
identifies the operator induced by $\W_M$ with $\W_{M/N}$.
It remains to prove the assertion for spaces of dimension at most $d$.

Otherwise there are spaces $M_j$ of a fixed dimension $r\le d$,
after passage to a subsequence, such that $\|\W_{M_j}\|\to1$ and
none of the $M_j$ is $2$-Euclidean. In each $M_j$ choose $r$ vectors
in the closed unit ball maximizing the absolute determinant in any
fixed coordinates. They form a basis, and replacing one column by
any vector in the ball shows that each coordinate functional has
norm at most one. The norms $p_j$ in these bases satisfy
\[
 \|x\|_\infty\le p_j(x)\le\|x\|_1\qquad (x\in\K^r).
\]
They are uniformly bounded and equicontinuous on the Euclidean unit
sphere. Passing to a further subsequence gives uniform convergence
there to the restriction of a norm $p$. For this norm $\W$ is a
contraction and hence an isometry, since $\W^2=I$. It follows that
\[
 p(x+y)^2+p(x-y)^2=2p(x)^2+2p(y)^2 .
\]
By the Jordan--von Neumann theorem \cite{jvn}, $p$ is a Hilbert norm.
For large $j$ we have $\tfrac23p\le p_j\le\tfrac43p$ by uniform
convergence and the common lower bound. Thus $\tfrac23p$ exhibits
$M_j$ as $2$-Euclidean, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We choose the spaces $E_k=E(n_k,\theta_k)$ inductively.
Set $\theta_1=1/2$. Suppose $E_1,\ldots,E_{k-1}$ and $\theta_k$
are already fixed. On the finite-dimensional space
$P_k=(\bigoplus_{j<k}E_j)_{\ell_2}$ choose a Hilbert norm satisfying
$|p|_k\le\|p\|_{P_k}\le D_k|p|_k$ with $D_k\ge1$. Take $D_1=1$.
The same factor is available on $P_k^*$ by scaling the dual Hilbert
norm by $D_k^{-1}$.

With $n_0(D,b,\theta)$ as in Proposition~\ref{prop:transfer},
choose an integer $n_k$ such that
\[
 n_k>\max\big(\{n_j:1\le j<k\}\cup\{n_0(2D_k,k,\theta_k)\}\big).
\]
Fix $E_k=E(n_k,\theta_k)$. Only now choose $0<\theta_{k+1}<\theta_k$
so that
\begin{equation}\label{eq:choice}
 2^{\theta_{k+1}/2}\le1+\eta(2n_k).
\end{equation}
All parameters determining the lower bound on $n_k$ have therefore
been chosen before $n_k$.

Let $X=(\bigoplus_{k=1}^\infty E_k)_{\ell_2}$ and fix $k$. Write
\[
 X=E_k\oplus_2 F_k,\qquad
 F_k=P_k\oplus_2\Big(\bigoplus_{j>k} E_j\Big)_{\ell_2}.
\]
Give $F_k$ an auxiliary norm by replacing the norm of $P_k$ by
$|\cdot|_k$. The operator $\W$ on an $\ell_2$-sum has norm at most
the supremum of its norms on the summands, by summing the squared
inequalities. On the first summand it is an isometry when that
summand is nonzero. On each later summand its norm is bounded by
$2^{\theta_j/2}\le 2^{\theta_{k+1}/2}$ by \eqref{eq:geometry}.
In view of \eqref{eq:choice}, Lemma~\ref{lem:euclidean} applies to
this auxiliary norm with $d=2n_k$.

The original norm lies between the auxiliary norm and $D_k$ times
that norm. The same inequalities hold after passage to any quotient
and restriction to any subspace. Hence every subspace of dimension
at most $2n_k$ in any quotient of $F_k$ is $2D_k$-Euclidean.
The dual of an $\ell_2$-sum is the $\ell_2$-sum of the duals.
Applying the same argument to the scaled Hilbert norm on $P_k^*$
and using \eqref{eq:geometry} for $E_j^*$ gives the identical
conclusion for $F_k^*$.

The space $X$ is separable and reflexive, and the coordinate blocks
form an unconditional finite-dimensional decomposition. Suppose
$Y\subseteq X$ and both $Y$ and $X/Y$ have Schauder bases.
Then $Y^*$ has a basis as observed in Section~\ref{sec:intro}.
Choose an integer $k$ larger than the basis constants of the chosen
bases of $Y^*$ and $X/Y$. For this $k$, Lemma~\ref{lem:alternative}
applies to
\[
 (E_k\oplus_2 F_k)/Y
 \qquad\text{and}\qquad
 (E_k^*\oplus_2 F_k^*)/Y^\perp .
\]
In at least one of these quotients the map of the first summand
satisfies $d_\rho(A)\ge\gamma$. Proposition~\ref{prop:transfer}
with $D=2D_k$, $b=k$ and $\theta=\theta_k$ excludes a basis of
constant at most $k$ in that quotient. This contradicts the choice
of $k$.
\end{proof}

\section*{Acknowledgments}

The present manuscript was generated exclusively by GPT-Astra 6.3. It has so far undergone almost no human revision, and the mathematical arguments have not been subjected to systematic independent verification.

\end{document}